\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}

\hypersetup{pdftitle={The one-dimensional Image Conjecture over arbitrary coefficient algebras},pdfauthor={Christopher D. Long}}
\title{The one-dimensional Image Conjecture over arbitrary coefficient algebras}
\author{Christopher D. Long}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Let $A$ be a commutative unital $\mathbb Q$-algebra, $c\in A$ and $a\in A[t]$. We prove that the image of $c\,d/dt-a(t)$ on $A[t]$ is a Mathieu subspace, resolving Conjecture 6.1 of van den Essen and Zhao. Over a field, if $c$ is nonzero and $a$ is nonconstant, no nonzero polynomial has all its positive powers in the image. The field proof separates the branches of a polynomial map by logarithmic differentiation. Over a general ring, finitely many factorial moment equations control denominators after localization. A truncated exponential retains the nilpotent terms and a commutator removes the factors introduced in lifting back to the original ring. For each fixed polynomial whose positive powers lie in the image, a linear bound in the multiplier degree suffices for eventual membership.
\end{abstract}

\section{The one-dimensional problem}
A linear subspace $V$ of a commutative algebra is a Mathieu subspace if, whenever all positive powers of $f$ belong to $V$, the products $q f^m$ belong to $V$ for all sufficiently large $m$, for every fixed multiplier $q$. The threshold may depend on $f$ and $q$.

\begin{theorem}\label{main}
Let $A$ be any commutative unital $\Q$-algebra, $c\in A$, $a\in A[t]$, and
\[
 D=c\,d/dt-a(t).
\]
If $f^m\in D(A[t])$ for every $m\ge1$, then for every $q\in A[t]$ we have $qf^m\in D(A[t])$ for all sufficiently large $m$.
\end{theorem}

This is the assertion of van den Essen and Zhao \cite[Conjecture~6.1]{ez}. The domain of $D$ here is the polynomial ring. Their Conjecture~5.2 instead considers operators arising from classical orthogonal polynomials and intersects the image with the polynomial ring.

Van den Essen, Wright and Zhao \cite[Theorem~2.8]{ewz} treated the case $c=1$ and $a\in A$ a non-zero-divisor generating a radical ideal. Van den Essen and Zhao \cite[Corollary~6.4 and Theorems~7.1 and~7.6]{ez} treated monomials $a$ over $\C$, the case $c=1$ and $a\in A$ over a unique factorization domain, and the case $1\in D(A[t])$. Theorem~\ref{main} allows both zero divisors and nilpotent elements.

The field case with nonconstant $a$ gives a nilpotence statement over the original ring, but it does not allow us to discard the nonconstant coefficients. We first obtain integral estimates modulo their ideal and then control the accumulated errors by a power of that ideal. The finiteness needed for the localization step comes from a fixed list of one-variable factorial identities.

\section{A field and a nonconstant coefficient}

\begin{lemma}\label{field}
Over an algebraically closed field $K$ of characteristic zero, let $B\in K[t]$ have degree at least two. Set $D_0=d/dt-B'$. If $f^m\in D_0(K[t])$ for all $m\ge1$, then $f=0$.
\end{lemma}
\begin{proof}
Write $D_0u=u^\prime-B^\prime u$. For nonzero $u$, $\deg D_0u=\deg u+\deg B-1$. This excludes a nonzero constant $f$. Suppose $f$ is nonconstant, set $s=f(t)$ and consider
\[
 N=\{v\in K[t]\mid vf^m\in D_0(K[t])\text{ for all sufficiently large }m\}.
\]
This is a $K[s]$-submodule containing $1$. Write $W=K(s)N\subset K(t)$. We first prove
\begin{equation}\label{stable}
 BW\subset W.
\end{equation}

Define $\nabla v=D_0(v/f')$. By the product rule $\nabla(rv)=r\nabla v+(dr/ds)v$ for $r\in K(s)$. Choose a nonzero $b(s)\in K[s]$ with $f'\mid b(f)$, for example by taking sufficiently high powers of all critical-value factors. For $v\in N$ put $u=b(f)v/f'$. Since
\[
 D_0(uf^m)=f^m D_0u + m b(f)v f^{m-1},
\]
we have $D_0u\in N$, whence $\nabla v\in W$. Indeed $D_0u=b(s)\nabla v+b^\prime(s)v$. The product rule then gives $\nabla W\subset W$.

Take a finite splitting field $E$ of $f(X)-s$ over $K(s)$, with distinct roots $t_i$. The derivation $\delta=d/ds$ extends uniquely. Under $E\otimes_{K(s)}K(t)\simeq\prod_i E$, the connection, extended by $\nabla(e\otimes v)=\delta(e)\otimes v+e\otimes\nabla v$, has coordinates
\[
 \delta v_i+\lambda_i v_i,\qquad
 \lambda_i=-\delta F_i/F_i-\delta B_i,\qquad F_i=f'(t_i),\quad B_i=B(t_i).
\]
This follows from $\delta t_i=1/F_i$. The extended $W$ is stable under this connection. Take a reduced row echelon basis of that subspace. For a row $w$ with pivot $i$, its image under this operation is $\lambda_i w$, since both have the same entries in all pivot columns and belong to the same subspace. If $w_j\ne0$, then
\[
 \frac{\delta(w_jF_i/F_j)}{w_jF_i/F_j}=\delta(B_j-B_i).
\]
Write $y=B_j-B_i$ and $z=w_j F_i/F_j$. If $y$ is nonconstant, $E$ is finite separable over $K(y)$ and $\delta y\ne0$ (otherwise $\delta$ would vanish on $E$). Dividing the identity by $\delta y$ gives $(d z/d y)/z=1$. Multiplying the conjugates of $z$ over $K(y)$ and differentiating gives
\[
 \frac{R'(y)}{R(y)}=[E:K(y)],\qquad R=\operatorname{Norm}_{E/K(y)} z,
\]
since the derivation has a unique extension to the normal closure. This is impossible for a nonzero rational function, whose logarithmic derivative vanishes at infinity. Thus $B_j-B_i\in K$. An automorphism of $E/K(s)$ takes $t_i$ to $t_j$ by irreducibility of $f(X)-s$ (linear in $s$ before passing to fractions). Its finite order and trivial action on $K$ force that constant to be zero. Thus multiplying the row coordinatewise by $(B_j)_j$ multiplies it by $B_i$. This proves \eqref{stable} after extension, hence before extension by linear algebra.

It follows that $K[s,B]\subset W$. Since $t$ is integral over $K[s]$, so is $B$. Clearing denominators for a finite $K[s]$-generating set gives a single nonzero $h(s)$ with $h(s)K[s,B]\subset N$. Increase $h$ by a fixed power of $s$ so that
\begin{equation}\label{all}
 h(f)K[f,B]\subset D_0(K[t]).
\end{equation}
Indeed for each of the finitely many generators in $N$ after the first clearing, all sufficiently high multiples by powers of $s$ lie in the image. Taking the maximum threshold handles arbitrary polynomial combinations.

We claim that if $B^jG\in D_0(K[t])$ for every $j\ge0$, then $G\in B'K[B]$. For $G\ne0$ write $G=D_0u$. Applying $D_0$ to $B^{j+1}u$ shows $B^jB'u$ belongs to the image for every $j\ge0$. Thus $u'=G+B'u$ satisfies the same hypothesis and has smaller degree or is zero. Induction gives $u'\in B'K[B]$. Integrating in characteristic zero gives $u\in K[B]$, proving the claim.

Apply the claim to $h(f)$ and $fh(f)$ by \eqref{all}. Their ratio gives $f\in K(B)\cap K[t]=K[B]$ (a reduced denominator stays coprime to its numerator after substitution). Thus $0\ne h(f)\in K[B]\cap B'K[B]$, impossible since the nonzero degrees in these spaces are $0$ and $-1$ modulo $\deg B$, respectively.
\end{proof}

\section{Finite factorial identities}
For fixed $d\ge0$ use variables $X_0,\ldots,X_d$ and put
\[
 \mathcal L(x^i)=i!,\qquad
 P_l(X)=\mathcal L\left(\left(\sum_{i=0}^d X_i x^i\right)^l\right).
\]
\begin{lemma}\label{factor}
For some $N\ge1$ depending only on $d$, every monomial $X^\alpha$ of degree $N$ is a sum
$\sum_{l=1}^N U_{\alpha l}(X)P_l(X)$ over $\Q$ with $U_{\alpha l}$ homogeneous of degree $N-l$.
\end{lemma}
\begin{proof}
The common-zero assertion is the one-variable Factorial Conjecture \cite[Theorem~4.9]{ewz}, also used in \cite[Sec.~7]{ez}. We include a short proof for the finite identities needed here. At a nonzero common zero over $\overline{\Q}$ let $r$ be the first nonzero index. Work in a number field containing the coefficients, at a prime over a large rational prime $p$ where all are integral and $X_r$ is a unit. In $P_p/(rp)!$ the contribution from degree $rp$ is $X_r^p$. The next $p-1$ coefficients vanish modulo the prime by Frobenius. At higher indices the factorial quotient itself is divisible by $p$. This is impossible. The Nullstellensatz therefore puts some power of the homogeneous maximal ideal inside the ideal of all $P_l$. Taking homogeneous parts and solving the resulting rational linear systems proves the assertion.
\end{proof}

\section{The coefficient ring}
\begin{proof}[Proof of Theorem~\ref{main}]
Write $f=\sum_{j=0}^d f_jt^j$ and $a=\sum a_it^i$, and set $a_0=b$. Choose $u_l\in A[t]$ with $Du_l=f^l$ for $l\ge1$. There is nothing to prove if $f=0$.

\emph{Keeping track of the nilpotent terms.}
For every prime ideal of $A$ pass to an algebraic closure of the fraction field of the quotient. If $c$ and some $a_i$ with $i>0$ survive, Lemma~\ref{field} with $B'=a/c$ forces every $f_j$ to vanish there. Thus all $ca_i f_j$ for $i>0$ are nilpotent. Take $N$ from Lemma~\ref{factor} and let $R$ be the $\Q$-subalgebra generated by $c$ and the coefficients of $a,f,u_1,\ldots,u_N$. Only this finitely generated subalgebra needs to be Noetherian.

Put $I=(a_i:i>0)\subset R$. Each ideal $(cf_j)I$ has finitely many nilpotent generators, so some common $L\ge1$ gives
\begin{equation}\label{ann}
 h_j I^L=0,\qquad h_j=(cf_j)^L .
\end{equation}
Indeed a monomial of sufficiently high degree in those generators contains a vanishing power of at least one. We cannot in general replace $I^L$ by $I$.

\emph{Gaining powers of the constant term.}
In $S=R[1/b]$ write $T=c/b$ and let $R_0$ be the image of $R$ in $S$. Put
\[
 Y_i=T^i f^{(i)}(t)/i!,\qquad \sum_iY_ix^i=f(t+Tx).
\]
Inclusions involving $I$ in $S$ use its image. The formulas include the zero localization. Modulo $IS[t]$ the operator becomes $c\,d/dt-b$. Inverting it by the finite derivative series on each polynomial gives
\[
 P_l(Y)=\sum_{k\ge0}T^k(f^l)^{(k)}
 \equiv -b u_l\pmod{IS[t]}\qquad(1\le l\le N).
\]
Let $V$ be the $R_0[t]$-span in $S[t]$ of the $Y$-monomials of degree less than $N$. Then $b^{d(N-1)}V\subset R_0[t]$. By induction, for $|\alpha|=m$,
\[
 Y^\alpha\in b^{\lfloor m/N\rfloor}V+IS[t].
\]
Indeed apply Lemma~\ref{factor} to a factor of degree $N$ and use the congruence. Modulo the ideal, every summand gains a factor $b$ and drops in $Y$-degree by between one and $N$.

Fix $h=h_j$. We claim that for every $w\ge0$,
\begin{equation}\label{gain}
 hY^\alpha\in b^w hR_0[t]\quad\text{for all sufficiently large }|\alpha|.
\end{equation}
Set $B_0=N(d(N-1)+1)$. Every monomial of degree $B_0$ belongs to $bR_0[t]+IS[t]$. Since there are only finitely many, we can take a single $H\ge0$ so that each belongs to
\[
 bR_0[t]+b^{-H}IR_0[t].
\]
This just clears denominators in the error terms. Write $m=qB_0+r$, $0\le r<B_0$, and split a monomial into $q$ full blocks and a remainder. After multiplication by $h$, terms choosing the error from at least $L$ blocks vanish by \eqref{ann}. Every other term belongs to
\[
 b^{q-(H+1)(L-1)-d(B_0-1)}hR_0[t],
\]
which proves \eqref{gain}.

\emph{A polynomial inverse on the annihilated part.}
Let $a_+=a-b$. Define $Z(t,x)$ by $Z(t,0)=0$ and $b\partial_x Z=a_+(t+Tx)$. Then $Z\in IS[t,x]$ and
\[
 c\partial_t Z=a_+(t+Tx)-a_+(t)
\]
by differentiation in $x$ and agreement at zero. No division by $c$ is involved. Put $W=h\sum_{j=0}^{L-1}(-Z)^j/j!$. For $\partial=\partial_t$ or $\partial_x$, $\partial W=-W\partial Z$ because $h I^L=0$. Thus for $G=Wg(t+Tx)$, $g\in R[t]$, the chain rule gives
\[
 D_tG=b(\partial_x-1)G,\qquad
 D_t\big(-b^{-1}\mathcal L_x(G)\big)=G(t,0)=hg(t),
\]
using $\mathcal L_x((\partial_x-1)G)=-G(t,0)$ on monomials.

Take $g=t^r f^m$ for fixed $r$. The coefficients of
$-b^{-1}W(t,x)(t+Tx)^r$ lie in $b^{-w}hR_0[t]$ for some fixed $w$ independent of $m$. Multiplication by $f(t+Tx)^m$ introduces only $Y$-monomials of degree $m$. Each product of one such monomial and one of the fixed coefficients belongs to $hR_0[t]$ by \eqref{gain}. Applying $\mathcal L_x$ takes an integral linear combination of these products. The resulting preimage lifts to $hU$, $U\in R[t]$, for all sufficiently large $m$.

\newpage
\emph{Repairing the localization error.}
Put $E=h t^r f^m-D(hU)$ in $R[t]$. Every coefficient is in $hR$, so $I^L E=0$. Localization kills $E$, and the ideals $\operatorname{ann}_R(b^k)$ stabilize. Hence $b^K E=0$ for a fixed $K\ge1$ independent of $r,m,h$. Let $J$ be integration with zero constant term, and $B$ the operator $v\mapsto a(t)Jv$. Then $DJ=c-B$. With $s=K+L-1$ we have $B^s E=0$, since the coefficients of $B^s E$ lie in the product of $(bR+I)^s$ with the coefficient ideal of $E$, and $(bR+I)^s\subset b^K R+I^L$. Thus
\[
 D\left(J\sum_{i=0}^{s-1}c^{s-1-i}B^i E\right)
 =c^s E-B^s E=c^s E .
\]
This gives $c^s h_j t^r f^m\in D(R[t])$ eventually for every $r,j$.

\emph{Removing the remaining factors.}
Set $M=(d+1)(L-1)+1$. In every term of $f^M$ at least one $f_j$ occurs $L$ times. Hence $c^L f^M$ is an $R[t]$-linear combination of the $h_j$. Expanding the finitely many fixed multipliers in monomials now gives, for $e=s+L$,
\[
 c^e q f^m\in D(A[t])\quad(m\gg_q1)
\]
for every $q\in A[t]$. If this holds at any $e\ge1$, use
\[
 D(c^{e-1}u_1 q f^{m-1})
 =c^{e-1}q f^m+c^e u_1 q'f^{m-1}
 +(m-1)c^e u_1 q f'f^{m-2}.
\]
The last two terms belong to the image eventually by the assertion for the fixed markers $u_1q'$ and $u_1qf'$. Descent to $e=0$ proves the theorem.
\end{proof}

\section{Dependence on the multiplier}
\begin{corollary}
Under the hypotheses of Theorem~\ref{main}, suppose $f^m\in D(A[t])$ for every positive $m$. There are constants $C_0,C_1\ge0$ such that for every nonzero $q\in A[t]$ and $m\ge1$,
\[
 m\ge C_0+C_1\deg q\quad\Longrightarrow\quad qf^m\in D(A[t]).
\]
\end{corollary}
\begin{proof}
In the proof of \eqref{gain} the required degree is bounded by an affine function of $w$ with slope $B_0$. For the multiplier $t^r$, the exponent $w$ can be chosen as a fixed constant plus $r$, since $(t+Tx)^r$ costs at most $r$ powers of $b$ in denominators. Passing to an arbitrary polynomial of degree $r$ uses $A$-linearity. The exponent $K$ is uniform, and expanding $f^M$ increases the required degree by at most a fixed amount. Each commutator step increases the multiplier degree by at most a constant depending on $u_1$ and $f$ and shifts the exponent by at most two. The number of steps is fixed.
\end{proof}

If only sufficiently high powers of $f$ lie in the image, apply the theorem to $f^n$ for one sufficiently large $n$ and use the finitely many multipliers $qf^j$, $0\le j<n$. This gives the same eventual conclusion and a linear threshold after adjusting constants. Over an arbitrary characteristic-zero field with $c\ne0$ and $a$ nonconstant, extension to an algebraic closure and Lemma~\ref{field} applied to $f^n$ show $f=0$.

\paragraph{Linear growth can be necessary.}
Take $A=\Q[b]$ with $b$ an indeterminate, $D=d/dt-b$ and $f=b$. For $q=t^r$ one has
\[
 b^m t^r\in D(A[t])\quad\Longleftrightarrow\quad m\ge r+1
 \qquad(m\ge1).
\]
Compare \cite[Lemma~7.3(i)]{ez}. Indeed over $\Q(b)$ the unique polynomial preimage is
\[
 -\sum_{k=0}^r b^{m-1-k}\frac{r!}{(r-k)!}\,t^{r-k}.
\]
Its constant coefficient belongs to $A$ exactly when every coefficient does, giving the asserted threshold.

\paragraph{Why the ideal power matters.}
To illustrate \eqref{ann}, take $A=\Q[\epsilon]/(\epsilon^2)$, $c=f=1$ and $a=1+\epsilon t$. Then $D(-1+\epsilon(t+1))=1$, yet $h_0 I=(\epsilon)\ne0$ for every $L$. Only the statement with a power of the ideal holds in general.

\section*{Acknowledgments and disclosure}
Christopher D. Long directed the research. OpenAI ChatGPT and Codex assisted with mathematical arguments, literature searches, drafting, adversarial review and computational checks. The text is primarily AI-generated. Human understanding covers the statements and results. The proofs have not been independently verified by a human or formalized.
Correspondence to \href{mailto:galizur@gmail.com}{\texttt{galizur@gmail.com}}.

\begingroup\small\raggedright

\endgroup
\end{document}